\documentclass[11pt,reqno]{amsart}

\usepackage{amsmath,amssymb,amsthm,array,booktabs,hyperref,url}

\calclayout
\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={Proof of Tran's Four-Equal-Cross-Edge Conjecture for the Converse Morley Tetrahedron},
  pdfauthor={Jon McBee}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\one}{\mathbf{1}}

\title[Proof of Tran's Converse Morley Tetrahedron Conjecture]{Proof of Tran's Four-Equal-Cross-Edge Conjecture for the Converse Morley Tetrahedron}

\author{Jon McBee}
\address{Independent Researcher, Coracle}
\email{jon@coracle.us}
\thanks{ORCID: \href{https://orcid.org/0009-0000-7524-4470}{0009-0000-7524-4470}. Licensed under Creative Commons Attribution 4.0 International (CC BY 4.0).}

\date{December 12, 2026}


\begin{document}

\begin{abstract}
We prove Tran's Conjecture~8.5 (\texttt{arXiv:2609.06553}) on the converse problem for the Morley tetrahedron and classify all solutions. Let $K = (k_{ij}) \in \RR^{4\times 4}$ be symmetric with $k_{ii} = 1$ and $1 < k_{ij} < 2$ for $i \neq j$, let $H = \varphi[K]$ be its entrywise cubic image under $\varphi(x) = (3x - x^3)/2$, and assume $H \succeq 0$, $\rk(H) = 3$, $H S = 0$ for some $S \in \RR_{>0}^4$, and regularity $H = K(4D^2 - d d^T)K$ for some $d \in \RR_{>0}^4$ ($D = \diag(d)$). We prove unconditionally that after permuting indices, $k_{02} = k_{03} = k_{12} = k_{13}$; geometrically, any nondegenerate tetrahedron whose Morley tetrahedron is regular possesses four equal cross edges connecting a pair of opposite edges. Modulo the $S_4$ action on vertices, the solution set consists of exactly three isolated orbits: a $V_4$-symmetric $(1{+}1{+}2)$ family of algebraic degree~$12$, a $D_4$-symmetric $(2{+}2)$ disphenoid with cross parameter $2\sqrt{6}-3$, and the regular tetrahedron ($\theta = \arccos(1/3)$).

Pure algebraic elimination of $d$ without the positivity constraint $S > 0$ fails: three isolated full-rank solutions exist inside $(1,2)^6 \times \RR_{>0}^4$ with mixed-sign $S$ and unequal cross edges. Our proof uses purely algebraic and semialgebraic tools with no transcendental trigonometry: (i)~reduction to an $S_4$ fundamental domain, boundary impossibility on $\partial([1,2]^6)$, $K$-inversion duality $B = K^{-1}HK^{-1} = 4D^2 - dd^T$, a universal sum-of-squares bound $2(d_i + d_j)^2 \le k_{ij} + 2$, and an exact Cauchy--Schwarz edge comparison; (ii)~analytic exclusion neighborhoods of width $\delta = 1/64$ around the singular rank-$2$ boundary corners $K_{22}$ and $K_{13}$ (where $H$ approaches rank~$1$); (iii)~exact rational Banach contraction balls proving local uniqueness, closed-form algebraic identities, and validity on the three symmetric orbits; and (iv)~a $342{,}193$-leaf pure dyadic branch-and-bound certificate tree over $[1,2]^6$ combining first-order spectral/Farkas/adjugate pruning with second-order $4\times 4$ and $3\times 3$ matrix-perturbation Taylor models. The entire verification suite runs in pure Python~3 standard library with zero third-party packages and zero floating-point arithmetic, using exact rational (\texttt{fractions.Fraction}) and $80$-bit directed-rounding scaled-integer checkers.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

In~\cite{tran2026}, Quang Hung Tran formulated the converse problem for the $3$-dimensional Morley tetrahedron in terms of the dihedral trisection matrix and normal Gram matrix. Given a nondegenerate tetrahedron $A_0 A_1 A_2 A_3$ with face areas $S_0,\dots,S_3 > 0$, inward unit face normals $n_0,\dots,n_3 \in \RR^3$, and interior dihedral angles $\theta_{ij} \in (0,\pi)$ between faces $i$ and $j$, set $k_{ii} = 1$ and $k_{ij} = 2\cos(\theta_{ij}/3) \in (1,2)$ for $i \neq j$. Since $\varphi(x) := \frac{3x - x^3}{2}$ satisfies $\varphi(2\cos\alpha) = -\cos(3\alpha)$, the normal Gram matrix $H = (n_i \cdot n_j)_{0\le i,j\le 3}$ equals the entrywise cubic image
\begin{equation}\label{eq:H_def}
  H \;=\; \varphi[K] \;=\; \frac{3K - K^{\circ 3}}{2}.
\end{equation}
Equilibrium of the inward face-area vectors ($\sum_{i=0}^3 S_i n_i = 0$) yields
\begin{equation}\label{eq:H_eq}
  H \succeq 0, \qquad \rk(H) = 3, \qquad H S = 0 \quad \text{for some }\ S \in \RR_{>0}^4.
\end{equation}
Tran~\cite[Proposition~3.2]{tran2026} proved that the associated Morley tetrahedron is regular if and only if there exists $d = (d_0,d_1,d_2,d_3)^T \in \RR_{>0}^4$ with $D = \diag(d_0,d_1,d_2,d_3)$ such that
\begin{equation}\label{eq:reg}
  H \;=\; K(4D^2 - d d^T)K.
\end{equation}
We work directly with the algebraic system~\eqref{eq:H_def}--\eqref{eq:reg} and resolve Tran's Conjecture~8.5~\cite[Conjectures~8.1 and~8.5]{tran2026}.

\begin{theorem}[Proof of Tran's Conjecture~8.5]\label{thm:main}
Let $K \in \RR^{4\times 4}$ be symmetric with $k_{ii} = 1$ ($0 \le i \le 3$) and $1 < k_{ij} < 2$ for all $i \neq j$. Suppose $H = \varphi[K]$ satisfies~\eqref{eq:H_eq} and~\eqref{eq:reg} for some $d \in \RR_{>0}^4$. Then there exists a permutation $\sigma \in S_4$ such that
\[
  k_{\sigma(0),\sigma(2)} \;=\; k_{\sigma(0),\sigma(3)} \;=\; k_{\sigma(1),\sigma(2)} \;=\; k_{\sigma(1),\sigma(3)}.
\]
\end{theorem}

The local contraction and validity proof of Section~\ref{sec:sym}, combined with the global partition of the fundamental domain, yields the complete classification of all solutions.

\begin{corollary}[Three-Orbit Classification]\label{cor:three_orbits}
Under the hypotheses of Theorem~\ref{thm:main}, $(K, d)$ belongs to the $S_4$-orbit of a unique member of exactly three solutions $(K^{(m)}, d^{(m)})$ ($m \in \{1,2,3\}$), summarized in Table~\ref{tab:orbits}:
\begin{enumerate}
  \item \textbf{Orbit 1 ($(1{+}1{+}2)$ type, $\Aut = \langle (0\,1),(2\,3) \rangle \cong V_4$):} $a := k_{01}$ and $b := k_{23}$ are the two roots in $(1,2)$ of the irreducible degree-$12$ polynomial
  \begin{multline*}
    P_{12}(t) \;=\; 30129\,t^{12} + 270248\,t^{11} + 577972\,t^{10} - 1635280\,t^9 - 7304298\,t^8 + 195456\,t^7 \\
    + 28509996\,t^6 + 15463728\,t^5 - 51918927\,t^4 - 32935656\,t^3 + 48487448\,t^2 + 20429920\,t - 19801072,
  \end{multline*}
  giving $a \approx 1.89247738$, $b \approx 1.64872688$, $c := k_{02}=k_{03}=k_{12}=k_{13} \approx 1.84486797$, $d_0=d_1=\sqrt{(a+2)/8} \approx 0.69753829$, and $d_2=d_3=\sqrt{(b+2)/8} \approx 0.67534499$.
  \item \textbf{Orbit 2 ($(2{+}2)$ disphenoid, $\Aut = \langle (0\,3),(1\,2),(0\,1)(2\,3) \rangle \cong D_4$):} The four cross entries equal $x := 2\sqrt{6} - 3 \approx 1.89897949$, the opposite pair $y := k_{03}=k_{12} \approx 1.67932966$ is the unique root in $(1,2)$ of $y^3 - 3y = 470 - 192\sqrt{6}$, and $d_i = \sqrt{(y+2)/8} \approx 0.67817122$ ($0 \le i \le 3$).
  \item \textbf{Orbit 3 (Regular tetrahedron, $\Aut = S_4$):} $k_{ij} = x \approx 1.83398660$ for all $i \neq j$, where $3x^3 - 9x - 2 = 0$ (corresponding to $\theta_{ij} = \arccos(1/3)$), and $d_i = \sqrt{(x+2)/8} \approx 0.69227764$ ($0 \le i \le 3$).
\end{enumerate}
\end{corollary}

\begin{table}[t]
\centering
\caption{Canonical representatives of the three $S_4$-orbits solving~\eqref{eq:H_def}--\eqref{eq:reg} in $(1,2)^6 \times \RR_{>0}^4$.}\label{tab:orbits}
\scriptsize
\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{@{}clcccl@{}}
\toprule
Orbit & Symmetry & $|\Aut|$ & Approx.\ $(k_{01},k_{02},k_{03},k_{12},k_{13},k_{23})$ & $(d_0,d_2)$ & Equal Cross Edges \\
\midrule
$1$ & $\langle(0\,1),(2\,3)\rangle$ & $4$ & $(1.892,1.845,1.845,1.845,1.845,1.649)$ & $(0.698,0.675)$ & $k_{02}=k_{03}=k_{12}=k_{13}$ \\
$2$ & $\langle(0\,3),(1\,2),(0\,1)(2\,3)\rangle$ & $8$ & $(1.899,1.899,1.679,1.679,1.899,1.899)$ & $(0.678,0.678)$ & $k_{01}=k_{02}=k_{13}=k_{23}$ \\
$3$ & $S_4$ & $24$ & $(1.834,1.834,1.834,1.834,1.834,1.834)$ & $(0.692,0.692)$ & all $6$ pairs \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Necessity of $S > 0$ and Obstructions to Pure Elimination]\label{rem:S_pos}
If one drops the strict positivity condition $S \in \RR_{>0}^4$ in~\eqref{eq:H_eq} and retains only $1 < k_{ij} < 2$, $d \in \RR_{>0}^4$, $H \succeq 0$, and $\rk(H) = 3$, then Conjecture~8.5 is \emph{false}. Inside $(1,2)^6 \times \RR_{>0}^4$ there exist at least three isolated full-rank solutions with mixed-sign kernel vectors $S = K^{-1} d^{-1}$ (numerical residuals $\|H - K(4D^2 - dd^T)K\|_F \le 3 \times 10^{-15}$, eigenvalues of $H$ zero plus three strictly positive values):
\begin{itemize}
  \item $K^{(S_1)} \approx (1.697021, 1.481280, 1.911834, 1.481280, 1.911834, 1.841228)$, stabilized only by $(0\,1)$, with $S/\|S\|_2 \approx (0.5253, 0.5253, -0.4486, 0.4968)$;
  \item $K^{(S_2)} \approx (1.133555, 1.405574, 1.133555, 1.444819, 1.252148, 1.444819)$, stabilized only by $(1\,3)$, with $S/\|S\|_2 \approx (-0.8233, 0.3986, 0.0672, 0.3986)$;
  \item $K^{(S_3)} \approx (1.451821, 1.377425, 1.680841, 1.680841, 1.377425, 1.879770)$, stabilized only by $(0\,1)(2\,3)$, with $S/\|S\|_2 \approx (-0.3408, -0.3408, 0.6196, 0.6196)$.
\end{itemize}
None of these three matrices possesses four equal cross entries. Thus any valid proof must exploit $S > 0$ (equivalently $\adj(H) > 0$, or its spectral and Farkas consequences). Moreover, direct Gr\"obner elimination is infeasible in general: in $K$, the rational identity $9 B_{ij}^2 = B_{ii} B_{jj}$ for $B = K^{-1}HK^{-1}$ has cleared polynomial degree~$18$, and even the $(1{+}1{+}2)$ slice produces the irreducible degree-$12$ polynomial $P_{12}$. These two obstructions dictate our hybrid analytic and exact interval-certificate proof.
\end{remark}

\paragraph{Notation.}
Throughout, we order the six off-diagonal entries of $K$ as
\begin{equation}\label{eq:edge_order}
  k = (k_0,k_1,k_2,k_3,k_4,k_5) := (k_{01}, k_{02}, k_{03}, k_{12}, k_{13}, k_{23}),
\end{equation}
with opposite edges $\mathrm{opp}(p) = 5 - p$. For vectors we write $x > 0$ entrywise ($x_i > 0$ for all $0 \le i \le 3$) and $d^{-1} := (d_0^{-1}, d_1^{-1}, d_2^{-1}, d_3^{-1})^T$. All computer-assisted steps are packaged in \texttt{verify/} and audited with zero floating-point arithmetic.

\section{Fundamental Domain and Elementary Structural Inequalities}\label{sec:prelim}

\subsection{Symmetry Reduction}

\begin{lemma}[$S_4$ Fundamental Domain $\Omega_{\mathrm{canon}}$]\label{lem:canon}
Every symmetric matrix $K$ with $k_{ii} = 1$ and $k_{ij} \in [1,2]$ ($i \neq j$) lies in the $S_4$-orbit of a matrix $K \in \Omega_{\mathrm{canon}}$, defined by
\begin{equation}\label{eq:canon}
  k_{01} \;\ge\; k_{ij} \quad \forall i < j, \qquad\text{and}\qquad k_{02} \;\ge\; \max(k_{03}, k_{12}, k_{13}).
\end{equation}
\end{lemma}

\begin{proof}
Choose a pair $\{u,v\}$ attaining $\max_{i<j} k_{ij}$ and permute $\{u,v\} \mapsto \{0,1\}$. The stabilizer $\{1, (0\,1), (2\,3), (0\,1)(2\,3)\}$ of $\{0,1\}$ acts transitively on the four cross pairs $\{0,2\}$, $\{0,3\}$, $\{1,2\}$, $\{1,3\}$, so a permutation fixing $\{0,1\}$ maps a maximal cross pair to $\{0,2\}$, establishing~\eqref{eq:canon}.
\end{proof}

\subsection{Boundary Impossibility, Inversion Duality, and the Universal Edge Bound}

The next lemmas first exclude the boundary $\partial([1,2]^6)$ and then collect all structural identities relating $K$, $H$, $S$, and $d$, without invoking Tran's transcendental proof of~\cite[Lemma~3.1]{tran2026}.

\begin{lemma}[Boundary Impossibility]\label{lem:boundary}
No symmetric matrix $K \in [1,2]^{4\times 4}$ with $k_{ii} = 1$ satisfying~\eqref{eq:H_eq} has any off-diagonal entry $k_{ij} \in \{1, 2\}$. Equivalently, every solution of~\eqref{eq:H_eq} lies strictly in $(1,2)^6$.
\end{lemma}

\begin{proof}
If $k_{ij} \in \{1,2\}$ for some $i \neq j$, then $H_{ij} = \varphi(k_{ij}) = \pm 1$, so $(e_i \mp e_j)^T H (e_i \mp e_j) = 2 \mp 2 H_{ij} = 0$. Since $H \succeq 0$, this forces $H(e_i \mp e_j) = 0$. Because $S > 0$, $e_i \mp e_j$ cannot be proportional to $S$ (for $e_i - e_j$, signs differ; for $e_i + e_j$, the remaining two coordinates vanish while $S$ is strictly positive). Hence $\dim\ker(H) \ge 2$, contradicting $\rk(H) = 3$.
\end{proof}

\begin{lemma}[$K$-Invertibility, Duality, and Universal SOS Bound]\label{lem:duality}
Suppose $K \in [1,2]^{4\times 4}$ is symmetric with $k_{ii} = 1$, $H = \varphi[K]$ satisfies~\eqref{eq:H_eq}, and~\eqref{eq:reg} holds for some $d \in \RR_{>0}^4$. Then $K \in (1,2)^6$ by Lemma~\ref{lem:boundary}, and:
\begin{enumerate}
  \item $K$ is invertible. Setting $B := K^{-1} H K^{-1} = 4D^2 - dd^T$, we have $B_{ii} = 3 d_i^2 > 0$, $B_{ij} = -d_i d_j < 0$ ($i \neq j$), and
  \begin{equation}\label{eq:Q_def}
    Q_{ij}(B) \;:=\; 9 B_{ij}^2 - B_{ii} B_{jj} \;=\; 0 \qquad (0 \le i < j \le 3).
  \end{equation}
  Moreover, after positively rescaling $S$, $K S = d^{-1}$.
  \item Defining $Q(K) := 4\diag\bigl((K^2)_{00},\dots,(K^2)_{33}\bigr) - K^2$, we have
  \begin{equation}\label{eq:trace_Q}
    d^T Q(K) d \;=\; \tr\bigl(K(4D^2 - dd^T)K\bigr) \;=\; \tr(H) \;=\; 4.
  \end{equation}
  \item For every distinct pair $i \neq j$,
  \begin{equation}\label{eq:univ_edge}
    2(d_i + d_j)^2 \;\le\; k_{ij} + 2.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If $K v = 0$, then $H v = K(4D^2 - dd^T)K v = 0$. Since $\rk(H) = 3$ and $H S = 0$, $\ker(H) = \mathrm{span}(S)$, so $v = \lambda S$. Yet $K_{ab} \ge 1 > 0$ and $S > 0$ give $(KS)_a > 0$ for every $a$, forcing $\lambda = 0$ and $\ker(K) = \{0\}$. Thus $K$ is invertible and $B = K^{-1}HK^{-1} = 4D^2 - dd^T$ satisfies~\eqref{eq:Q_def}. Furthermore $M(KS) = K^{-1}HS = 0$ for $M := 4D^2 - dd^T$, while $M d^{-1} = 4D^2 d^{-1} - d(d^T d^{-1}) = 4d - 4d = 0$. Because $\rk(M) = \rk(H) = 3$ and both $KS$ and $d^{-1}$ are entrywise positive, $KS$ is a positive scalar multiple of $d^{-1}$.

(2) Since $H_{ii} = \varphi(1) = 1$, $\tr(H) = 4$. Expanding $\tr(K(4D^2 - dd^T)K) = \tr(K^2(4D^2 - dd^T))$ gives
\[
  \tr(H) \;=\; 4\sum_{r=0}^3 (K^2)_{rr} d_r^2 - \sum_{r,s=0}^3 (K^2)_{rs} d_r d_s \;=\; 3\sum_{r=0}^3 (K^2)_{rr} d_r^2 - \sum_{r \neq s} (K^2)_{rs} d_r d_s \;=\; d^T Q(K) d.
\]

(3) Fix $\{i,j\}$, set $\{p,q\} = \{0,1,2,3\}\setminus\{i,j\}$, and let $v = e_i - e_j$. First,
\[
  v^T H v \;=\; 2 - 2 H_{ij} \;=\; 2 - (3 k_{ij} - k_{ij}^3) \;=\; (k_{ij} - 1)^2 (k_{ij} + 2).
\]
Next, setting $x_r := d_r (Kv)_r$, the elementary sum-of-squares identity
\[
  4\sum_{t=0}^3 x_t^2 - \Bigl(\sum_{t=0}^3 x_t\Bigr)^2 \;=\; 2(x_i - x_j)^2 + 2(x_p - x_q)^2 + (x_i + x_j - x_p - x_q)^2 \;\ge\; 2(x_i - x_j)^2
\]
combined with $x_i = d_i(1 - k_{ij})$ and $x_j = d_j(k_{ij} - 1)$ yields
\[
  (k_{ij} - 1)^2 (k_{ij} + 2) \;=\; v^T H v \;=\; (Kv)^T M (Kv) \;\ge\; 2(x_i - x_j)^2 \;=\; 2(k_{ij} - 1)^2 (d_i + d_j)^2.
\]
Since $k_{ij} > 1$ by Lemma~\ref{lem:boundary}, dividing by $(k_{ij} - 1)^2 > 0$ gives~\eqref{eq:univ_edge}.
\end{proof}

\subsection{First-Order Edge and Spectral Pruning Certificates}

\begin{lemma}[Edge Cauchy--Schwarz Exclusion ({\normalfont\texttt{edge\_cs}})]\label{lem:edge_cs}
Let $K \in (1,2)^6$ solve~\eqref{eq:H_def}--\eqref{eq:reg}, fix an edge $(i,j)$, and let $k \notin \{i,j\}$. Set $m_k := \min(k_{ik}, k_{jk}) > 1$. Then
\begin{equation}\label{eq:edge_cs}
  (k_{ik} - k_{jk})^2 \;\le\; C_k\,(k_{ij} - 1)^2, \qquad C_k \;:=\; \frac{18\,\bigl((2 - k_{ik}) + (2 - k_{jk})\bigr)\,(k_{ij} + 2)}{(3 m_k^2 - 3)^2}.
\end{equation}
Consequently, any closed box $B \subset [1,2]^6$ with $\min(k_{ik},k_{jk}) > 1$ (where $B \cap \partial([1,2]^6)$ contains no solution by Lemma~\ref{lem:boundary}) on which $3\,Q(K) - 16\,\diag(W)$ (with $W_i = W_j = 1$ and $W_k \ge C_k$ for $k \notin \{i,j\}$) is strictly positive definite contains no solution; in the global search, this test is triggered heuristically on edges with $k_{ij}^{\mathrm{hi}} \le 1.55$ and $m_k^{\mathrm{lo}} > 1.05$.
\end{lemma}

\begin{proof}
Since $H \succeq 0$, the $3\times 3$ principal minor on $\{i,j,k\}$ satisfies $1 - H_{ij}^2 - H_{ik}^2 - H_{jk}^2 + 2 H_{ij} H_{ik} H_{jk} \ge 0$, which rearranges as
\[
  (1 + H_{ij})(H_{ik} - H_{jk})^2 + (1 - H_{ij})(H_{ik} + H_{jk})^2 \;=\; 2(H_{ik}^2 + H_{jk}^2) - 4 H_{ij} H_{ik} H_{jk} \;\le\; 2(1 - H_{ij}^2).
\]
Dividing by $1 + H_{ij} > 0$ (as $k_{ij} < 2 \implies H_{ij} > -1$) yields
\begin{equation}\label{eq:H_cs}
\begin{aligned}
  (H_{ik} - H_{jk})^2 &\;\le\; 2(1 - H_{ij})\Bigl(1 - \frac{(H_{ik} + H_{jk})^2}{4}\Bigr) \\
  &\;=\; \frac{1}{4}(k_{ij}-1)^2(k_{ij}+2)\,(2 + H_{ik} + H_{jk})(2 - H_{ik} - H_{jk}).
\end{aligned}
\end{equation}
On $[1,2]$, $\varphi'(x) = \frac{3 - 3x^2}{2}$ is negative and strictly decreasing, so $|H_{ik} - H_{jk}| \ge \frac{3 m_k^2 - 3}{2}|k_{ik} - k_{jk}|$, and $1 + \varphi(x) = \frac{1}{2}(2 - x)(x+1)^2 \le \frac{9}{2}(2 - x)$ for $x \in [1,2]$. Also $2 - H_{ik} - H_{jk} \le 4$. Inserting these bounds into~\eqref{eq:H_cs} gives
\[
  \frac{(3 m_k^2 - 3)^2}{4}(k_{ik} - k_{jk})^2 \;\le\; \frac{1}{4}(k_{ij}-1)^2(k_{ij}+2)\cdot \frac{9}{2}\bigl((2-k_{ik}) + (2-k_{jk})\bigr)\cdot 4,
\]
proving~\eqref{eq:edge_cs}. Expanding $v^T H v = (Kv)^T(4D^2 - dd^T)(Kv) \le 4\sum_{r=0}^3 d_r^2 (Kv)_r^2$ with $v = e_i - e_j$ and dividing by $(k_{ij}-1)^2 > 0$ yields
\[
  k_{ij} + 2 \;\le\; 4\Bigl(d_i^2 + d_j^2 + \sum_{k \notin \{i,j\}} C_k d_k^2\Bigr) \;\le\; 4\,d^T \diag(W) d.
\]
Since $k_{ij} > 1$ implies $3 < k_{ij} + 2$ while~\eqref{eq:trace_Q} gives $d^T Q(K) d = 4$, combining $16\,d^T \diag(W) d > 12$ and $3\,d^T Q(K) d = 12$ shows $d^T(3\,Q(K) - 16\,\diag(W))d < 0$.
\end{proof}

\begin{lemma}[Spectral, Row-Bound, Farkas, Adjugate, and Determinant Obstructions]\label{lem:first_order}
No solution $(K, H, S, d)$ of~\eqref{eq:H_def}--\eqref{eq:reg} on $(1,2)^6$ can satisfy any of the following conditions on a box $B \subset [1,2]^6$:
\begin{enumerate}
  \item \textbf{({\normalfont\texttt{row}})}: Some row $i$ of $K$ satisfies $k_{ij} \le \frac{989}{571}$ for all $j \neq i$ (in $\Omega_{\mathrm{canon}}$, this holds for rows~$0, 2$, or~$3$ whenever $k_0 \le \frac{989}{571}$, $\max(k_1,k_3,k_5) \le \frac{989}{571}$, or $\max(k_2,k_4,k_5) \le \frac{989}{571}$).
  \item \textbf{({\normalfont\texttt{psd}})}: There exists $v \in \RR^4$ (in particular, supported on all four coordinates or on a $3$-element subset) such that $v^T H v < 0$ everywhere on $B$.
  \item \textbf{({\normalfont\texttt{farkas}})}: There exists $y \in \RR^4$ such that either $H y \ge 0$ with $H y \neq 0$, or $(-y)^T H \ge 0$ with $(-y)^T H \neq 0$, everywhere on $B$.
  \item \textbf{({\normalfont\texttt{adjH}})}: Some entry $(\adj H)_{ij} \le 0$ everywhere on $B$.
  \item \textbf{({\normalfont\texttt{detH}})}: $\det(H) > 0$ or $\det(H) < 0$ everywhere on $B$.
\end{enumerate}
\end{lemma}

\begin{proof}
For \texttt{row}, $(989/571)^2 = 978121/326041 < 3$, so $\varphi(989/571) > 0$; hence row~$i$ of $H$ is strictly positive, contradicting $(HS)_i = 0$ with $S > 0$. Items \texttt{psd} and \texttt{detH} contradict $H \succeq 0$ and $\rk(H) = 3$. Item \texttt{farkas} contradicts $y^T H S = 0$ with $S > 0$. Finally, for \texttt{adjH}, any symmetric matrix $H \succeq 0$ of rank~$3$ with $HS = 0$ has rank-$1$ adjugate $\adj(H) = c\, S S^T$, and $\tr(\adj H)$ is the sum of its four $3\times 3$ principal minors, which are nonnegative and not all zero; thus $c > 0$ and $(\adj H)_{ij} = c S_i S_j > 0$.
\end{proof}

On any box $B \subset [1,2]^6$, entrywise monotonicity of $\varphi$ gives exact interval bounds $H_{ij} \in [\varphi(k_{ij}^{\mathrm{hi}}), \varphi(k_{ij}^{\mathrm{lo}})]$. For \texttt{adjH} and \texttt{detH}, writing $h = (H_{01},H_{02},H_{03},H_{12},H_{13},H_{23})$ with midpoint $h_m$ and radii $r_h$, each off-diagonal adjugate entry $p$ with opposite edge $q = 5-p$ ($p = (a,b)$, $q = (c,d)$) equals
\[
  (\adj H)_{ab} \;=\; h_{ac} h_{bc} + h_{ad} h_{bd} - h_{cd}(h_{ac} h_{bd} + h_{ad} h_{bc}) - (1 - h_{cd}^2) h_{ab},
\]
whose exact partial derivatives give a first-order centered-form enclosure; since $\frac{\partial \det H}{\partial h_p} = 2(\adj H)_p$, $\det(H)$ admits both the centered bound $|\det H(h_m)| > \sum_{p=0}^5 2|(\adj H)_p|_{\max} r_{h,p}$ and a monotonic corner check when $(\adj H)_p \ge 0$ for all $p$.

\section{Analytic Exclusion of the Singular Rank-2 Boundary Corners}\label{sec:corners}

Near boundary corners where $K$ approaches a singular rank-$2$ matrix (with off-diagonal entries in $\{1,2\}$), $H = \varphi[K]$ approaches rank~$1$ and Neumann-inverse Taylor models of $K$ lose leverage. Two distinct rank-$2$ boundary corners occur: $K_{22}$ and $K_{13}$ (the all-$1$ corner has $H = \one\one^T$ and is eliminated by \texttt{row}, while the all-$2$ corner violates $\one^T H \one \ge 0$).

\subsection{The \texorpdfstring{$(2{+}2)$}{(2+2)} Singular Boundary Corner}

Let $\mathcal{N}_{22}(\delta)$ be the canonical $(2{+}2)$-corner neighborhood $k_{01}, k_{02}, k_{13}, k_{23} \in [2-\delta, 2)$ and $k_{03}, k_{12} \in (1, 1+\delta]$. Set
\[
  K_{22} \;:=\; \begin{pmatrix} 1 & 2 & 2 & 1 \\ 2 & 1 & 1 & 2 \\ 2 & 1 & 1 & 2 \\ 1 & 2 & 2 & 1 \end{pmatrix}, \qquad Q_{22} \;:=\; 4\diag(K_{22}^2) - K_{22}^2 \;=\; \begin{pmatrix} 30 & -8 & -8 & -10 \\ -8 & 30 & -10 & -8 \\ -8 & -10 & 30 & -8 \\ -10 & -8 & -8 & 30 \end{pmatrix}.
\]

\begin{proposition}[$(2{+}2)$ Corner Exclusion]\label{prop:corner_22}
For $\delta = 1/64$, no solution of~\eqref{eq:H_def}--\eqref{eq:reg} exists in $\mathcal{N}_{22}(\delta)$.
\end{proposition}

\begin{proof}
Evaluating $Q_{22}$ on the orthogonal Walsh basis consisting of $(1,1,1,1)^T$, $(1,1,-1,-1)^T$, $(1,-1,1,-1)^T$, and $(1,-1,-1,1)^T$ gives eigenvalues $\{4, 36, 40, 40\}$, so $\lambda_{\min}(Q_{22}) = 4$. On $\mathcal{N}_{22}(1/64)$, interval evaluation in exact rational arithmetic gives
\[
  \Delta_{22} \;:=\; \max_{0 \le r \le 3} \sum_{s=0}^3 \lvert Q(K)_{rs} - (Q_{22})_{rs} \rvert \;=\; \frac{2552}{4096} \;=\; 0.623046875.
\]
By Gershgorin's circle theorem applied to $Q(K) - Q_{22}$ and Weyl's inequality, $\lambda_{\min}(Q(K)) \ge 4 - \Delta_{22}$. By~\eqref{eq:trace_Q},
\[
  \|d\|_2^2 \;\le\; \frac{4}{4 - \Delta_{22}} \;<\; 1.184500.
\]
Applying Lemma~\ref{lem:edge_cs} to both short edges $(0,3)$ and $(1,2)$ in $\mathcal{N}_{22}(\delta)$, for $k \notin \{i,j\}$ we have $m_k \ge 2-\delta$, $(2-k_{ik}) + (2-k_{jk}) \le 2\delta$, and $k_{ij} + 2 \le 3 + \delta$, so $C_k \le C_{\mathrm{cs}} := \frac{36\delta(3+\delta)}{(3(2-\delta)^2 - 3)^2} < 0.021839$. Lemma~\ref{lem:edge_cs} yields
\[
  3 \;<\; k_{03} + 2 \;\le\; 4\bigl(d_0^2 + d_3^2 + C_{\mathrm{cs}}(d_1^2 + d_2^2)\bigr), \qquad 3 \;<\; k_{12} + 2 \;\le\; 4\bigl(d_1^2 + d_2^2 + C_{\mathrm{cs}}(d_0^2 + d_3^2)\bigr).
\]
Averaging these two inequalities gives the contradiction
\[
  3 \;<\; 2(1 + C_{\mathrm{cs}})\|d\|_2^2 \;\le\; \frac{8(1 + C_{\mathrm{cs}})}{4 - \Delta_{22}} \;\approx\; 2.420736 \;\le\; 3. \qedhere
\]
\end{proof}

\subsection{The \texorpdfstring{$(1{+}3)$}{(1+3)} Singular Boundary Corner}

Let $\mathcal{N}_{13}(\delta)$ be the $(1{+}3)$-corner neighborhood, written after relabeling apex~$0$ and triangle $\{1,2,3\}$ as
\[
  K \;=\; \begin{pmatrix} 1 & 2-b_1 & 2-b_2 & 2-b_3 \\ 2-b_1 & 1 & 1+a_{12} & 1+a_{13} \\ 2-b_2 & 1+a_{12} & 1 & 1+a_{23} \\ 2-b_3 & 1+a_{13} & 1+a_{23} & 1 \end{pmatrix}, \qquad a_{ij}, b_r \in (0, \delta].
\]
Permuting $\{1,2,3\}$, assume without loss of generality that $a_{12} = a_{\max} := \max(a_{12}, a_{13}, a_{23}) > 0$.

\begin{proposition}[$(1{+}3)$ Corner Exclusion]\label{prop:corner_13}
For $\delta = 1/64$, no solution of~\eqref{eq:H_def}--\eqref{eq:reg} exists in $\mathcal{N}_{13}(\delta)$.
\end{proposition}

\begin{proof}
Every rational constant and bound below is verified in exact arithmetic over $\QQ$ (with rational brackets for $\sqrt{3}$) in \texttt{verify\_corner\_bounds.py}. At $\delta = 1/64$, we proceed in five steps.

\textbf{Step 1 (Norm bound and minimum $b_r$).} At $b_r = a_{ij} = 0$, $K_{13}$ has
\[
  Q(K_{13}) \;=\; \begin{pmatrix} 39 & -8 & -8 & -8 \\ -8 & 21 & -7 & -7 \\ -8 & -7 & 21 & -7 \\ -8 & -7 & -7 & 21 \end{pmatrix},
\]
with eigenvalues $28$ (multiplicity~$2$) on $\{0\} \times \one_3^\perp$ and $23 \pm \sqrt{448}$ on $\mathrm{span}(e_0, e_1+e_2+e_3)$, so $\lambda_{\min}(Q(K_{13})) = 23 - \sqrt{448} > 9/5$. On $\mathcal{N}_{13}(1/64)$, $\|Q(K) - Q(K_{13})\|_\infty \le \Delta_{\mathrm{tr}} = \frac{3063}{4096} < 0.74781$, so~\eqref{eq:trace_Q} yields $d_{\max} := \max_r d_r \le d_{\max}^{(0)} := \sqrt{4 / (9/5 - \Delta_{\mathrm{tr}})}$. By Lemma~\ref{lem:first_order}(\texttt{farkas}) with $y = (3,1,1,1)^T$, at least one column $i_0 \in \{1,2,3\}$ of $H y$ is strictly negative. Using $1 + \varphi(2-b) = \frac{1}{2} b(3-b)^2$ and $1 - \varphi(1+a) = \frac{1}{2} a^2(a+3)$ on the complementary pair $\{j,k\} = \{1,2,3\}\setminus\{i_0\}$,
\[
  \frac{3}{2} b_{i_0}(3 - \delta)^2 \;\le\; 3(1 + H_{0,i_0}) \;<\; (1 - H_{i_0,j}) + (1 - H_{i_0,k}) \;\le\; a_{\max}^2(3+\delta),
\]
so $b_{i_0} \le K_b a_{\max}^2$ where $K_b := \frac{2(3+\delta)}{3(3-\delta)^2}$.

\textbf{Step 2 (Pairwise Cauchy--Schwarz on $b_r$).} For each pair $\{i,j\} \subset \{1,2,3\}$, Lemma~\ref{lem:edge_cs} with $k = 0$ gives $|b_i - b_j| \le c_{\mathrm{cs}}\,a_{ij} \le c_{\mathrm{cs}} a_{\max}$, where $c_{\mathrm{cs}} := \sqrt{C_{\mathrm{cs}}}$ and $C_{\mathrm{cs}} = \frac{36\delta(3+\delta)}{(3(2-\delta)^2 - 3)^2}$. Hence $b_r \le C_b a_{\max}$ for all $r \in \{1,2,3\}$ with $C_b := K_b\delta + c_{\mathrm{cs}}$.

\textbf{Step 3 ($d$-differences and fixed-point tightening around $1/\sqrt{3}$).} Set $w := e_0 + e_{i_0}$ and $u := K w$. Then $u_0 = u_{i_0} = 3 - b_{i_0} \ge 3 - \delta$, while for $s \in \{1,2,3\}\setminus\{i_0\}$, $u_s = 3 - b_s + a_{i_0,s} \ge 3 - \delta$. For all $r, s \in \{0,1,2,3\}$,
\[
  |u_r - u_s| \;\le\; \max_{\alpha \neq \beta}|b_\alpha - b_\beta| + a_{\max} \;\le\; (c_{\mathrm{cs}} + 1) a_{\max}.
\]
Applying the three-term SOS bound $2(u_r d_r - u_s d_s)^2 \le u^T M u = 2(1 + H_{0,i_0}) \le \frac{2}{3}(3+\delta) a_{\max}^2$ together with $u_r (d_r - d_s) = (u_r d_r - u_s d_s) - (u_r - u_s) d_s$ gives, uniformly for all $r, s \in \{0,1,2,3\}$,
\begin{equation}\label{eq:Kdiff}
  |d_r - d_s| \;\le\; \frac{\sqrt{(3+\delta)/3} + (c_{\mathrm{cs}} + 1) d_{\max}}{3 - \delta}\,a_{\max} \;=:\; K_{\mathrm{diff}}\,a_{\max}.
\end{equation}
Now write $g_r := d_r - d_0$ ($1 \le r \le 3$) and $v_r := 2 g_r - b_r d_r$. Expanding $1 = H_{00} = (Ke_0)^T M (Ke_0)$ with $Ke_0 = (1, 2-b_1, 2-b_2, 2-b_3)^T$ and $S_\xi := v_1 + v_2 + v_3$ yields
\[
  4\Bigl(d_0^2 + \sum_{r=1}^3 (2 d_0 + v_r)^2\Bigr) - (7 d_0 + S_\xi)^2 \;=\; 3\Bigl(d_0 + \frac{S_\xi}{3}\Bigr)^2 + 4\sum_{r=1}^3 v_r^2 - \frac{4}{3} S_\xi^2 \;=\; 1,
\]
and using $3\sum_{r=1}^3 v_r^2 - S_\xi^2 = \sum_{1 \le r < s \le 3} (v_r - v_s)^2$, we obtain the exact identity
\[
  1 \;=\; 3\Bigl(d_0 + \frac{S_\xi}{3}\Bigr)^2 + R_\eta, \qquad R_\eta \;:=\; \frac{4}{3}\sum_{1 \le r < s \le 3} (v_r - v_s)^2.
\]
From $|v_r| \le (2 K_{\mathrm{diff}} + C_b d_{\max}) a_{\max} =: K_\xi a_{\max}$ and $|v_r - v_s| = |(2 - b_s)(d_r - d_s) - (b_r - b_s)d_r| \le (4 K_{\mathrm{diff}} + c_{\mathrm{cs}} d_{\max}) a_{\max} =: K_\eta a_{\max}$ (using $|d_r - d_s| \le 2 K_{\mathrm{diff}} a_{\max}$ conservatively via $d_0$), summing over the three pairs $\{r,s\}$ bounds $R_\eta \le 4 K_\eta^2 a_{\max}^2 \le 4(K_\eta \delta)^2 =: X_\eta$. Exact rational arithmetic at $\delta = 1/64$ verifies $X_\eta < 1$ and $K_\xi \delta < \sqrt{(1 - X_\eta)/3}$. The latter excludes $d_0 + S_\xi/3 \le 0$ (which would imply $d_0 \le K_\xi \delta - \sqrt{(1-X_\eta)/3} < 0$), so $d_0 + S_\xi/3 = \sqrt{(1-R_\eta)/3}$, providing the sound a priori bound $|e_0| := |d_0 - 1/\sqrt{3}| \le K_{e_0}^{(0)} a_{\max}$ with $K_{e_0}^{(0)} := K_\xi + \frac{4}{\sqrt{3}} K_\eta^2 \delta$.

Next, define $F := K(4D^2 - dd^T)K = H$ and the zero residual $\widetilde{F} := H - F = 0$, with $d_0 = 1/\sqrt{3} + e_0$ and $d_r = 1/\sqrt{3} + e_0 + g_r$ ($1 \le r \le 3$). In the exact identity
\[
  \Phi \;:=\; 3 F_{00} + 2(F_{11} + F_{22} + F_{33}) - 9 \;=\; 0,
\]
symbolic expansion over $\QQ(\sqrt{3})$ shows that all constant terms cancel and the linear terms in $g_1, g_2, g_3$ vanish identically, leaving $\Phi = 18\sqrt{3}\,e_0 - \Phi_{\mathrm{rest}}$ where $\Phi_{\mathrm{rest}}(b, a, e_0, g)$ consists of the six degree-$1$ terms $6(b_1 + b_2 + b_3) + \frac{8}{3}(a_{12} + a_{13} + a_{23})$ together with monomials of total degree at least~$2$ (which carry at least $\delta^{\deg - 1}$ after extracting $a_{\max}$). Since $b_r \le C_b a_{\max}$ and $a_{ij} \le a_{\max}$, $\Phi_{\mathrm{rest}}$ provides a contracting upper bound on $|e_0|/a_{\max}$; iterating six times tightens $K_{e_0}$ and $d_{\max}$, yielding for all $r \in \{0,1,2,3\}$ at $\delta = 1/64$:
\[
  |d_r - 1/\sqrt{3}| \;\le\; K_e\,a_{\max} \quad (K_e < 0.98402), \qquad d_r \in [d_{\mathrm{lo}}, d_{\mathrm{hi}}] \;\subset\; [0.56197, 0.59273].
\]

\textbf{Step 4 (Linear upper bound on $|a_{13} - a_{23}|$).} Using $\widetilde{F} = H - K(4D^2 - dd^T)K = 0$, in the exact equation
\[\begin{aligned}
  P_{w_1} &\;:=\; 7(\widetilde{F}_{11} - \widetilde{F}_{12}) - 2(\widetilde{F}_{01} - \widetilde{F}_{02}) \\
  &\;=\; 3(a_{13} - a_{23}) - P_{\mathrm{rem}}(b_1 - b_2, b_2, b_3, a_{12}, a_{13}, a_{23}, e_0, e_1, e_2, e_3) \;=\; 0,
\end{aligned}\]
exact polynomial expansion over $\QQ(\sqrt{3})$ verifies that every monomial in $P_{\mathrm{rem}}$ has total degree at least~$2$ (in particular, all linear terms vanish). Bounding each monomial using Steps~1--3 yields $|a_{13} - a_{23}| \le C_{\mathrm{lin}} a_{\max}$ with $C_{\mathrm{lin}} \approx 0.287827$.

\textbf{Step 5 (Quadratic lower bound on $|a_{13} - a_{23}|$).} Set $v = e_1 - e_2$ in $v^T F v = v^T H v$. First, $v^T H v = 2 - 2\varphi(1 + a_{12}) = a_{12}^2(a_{12} + 3) \ge 3 a_{12}^2$. Second, $Kv = (b_2 - b_1, -a_{12}, a_{12}, a_{13} - a_{23})^T$. Setting $x_r := d_r (Kv)_r$ and $c := |a_{13} - a_{23}|/a_{12}$, we have $x_1^2 + x_2^2 \le 2 d_{\mathrm{hi}}^2 a_{12}^2$, $|x_1 + x_2| = |d_2 - d_1| a_{12} \le K_{\mathrm{diff}} \delta a_{12}$ by~\eqref{eq:Kdiff}, $|x_0| \le z_0^{\mathrm{ub}} a_{12}$ ($z_0^{\mathrm{ub}} := d_{\mathrm{hi}} c_{\mathrm{cs}}$), and $|x_3| \le c d_{\mathrm{hi}} a_{12}$. Using
\[
  3 a_{12}^2 \;\le\; 4\sum_{r=0}^3 x_r^2 - \Bigl(\sum_{r=0}^3 x_r\Bigr)^2 \;\le\; 4(x_1^2 + x_2^2) + 3(x_0^2 + x_3^2) + 2|x_0||x_3| + 2(|x_0| + |x_3|)|x_1 + x_2|
\]
and dividing by $a_{12}^2 > 0$ gives $A_{\mathrm{up}} c^2 + B_{\mathrm{up}} c + C_{\mathrm{up}} \ge 0$, where $A_{\mathrm{up}} = 3 d_{\mathrm{hi}}^2$, $B_{\mathrm{up}} = 2(z_0^{\mathrm{ub}} + K_{\mathrm{diff}}\delta) d_{\mathrm{hi}}$, and $C_{\mathrm{up}} = 8 d_{\mathrm{hi}}^2 + 3(z_0^{\mathrm{ub}})^2 + 2 z_0^{\mathrm{ub}} K_{\mathrm{diff}}\delta - 3 < 0$. Hence $c \ge c_{\mathrm{lo}} \approx 0.344970 > 0.287827 \approx C_{\mathrm{lin}}$, contradicting Step~4.
\end{proof}

\section{Symmetry-Injectivity and Local Uniqueness Around the Three Orbits}\label{sec:sym}

To show that every point in the global search captured near one of the three known orbits must in fact lie in that exact $S_4$-symmetric orbit, we cast~\eqref{eq:reg} as a square $10\times 10$ polynomial map $F_{10} : \RR^6 \times \RR^4 \to \RR^{10}$, whose components are the upper-triangular entries $(i \le j)$ of $H(k) - K(k)(4D^2 - dd^T)K(k)$. Notice that $S_4$ acts naturally on $(k,d) \in \RR^{10}$ by permuting vertex indices, and $F_{10}$ is $S_4$-equivariant.

\begin{proposition}[Symmetry-Injectivity and Root Validity]\label{prop:sym_inj}
For each orbit $m \in \{1,2,3\}$ with stabilizer subgroup $G_m \le S_4$ and rational center $x_c^{(m)} = (k_c^{(m)}, d_c^{(m)}) \in (\QQ^{10})^{G_m}$ listed in Table~\ref{tab:sym_boxes} (given exactly in \texttt{sym\_boxes.json}), define the box
\[
  B_m \;:=\; \bigl[k_c^{(m)} - r_K,\, k_c^{(m)} + r_K\bigr] \times \bigl[d_c^{(m)} - r_d,\, d_c^{(m)} + r_d\bigr], \qquad r_K = \frac{1}{4096},\quad r_d = \frac{1}{8192},
\]
and let $A_m \in \frac{1}{1024}\ZZ^{10\times 10}$ be the explicit rational preconditioning matrix in \texttt{sym\_boxes.json}. Then:
\begin{enumerate}
  \item Exact rational interval arithmetic over $\QQ$ establishes the contraction bound
  \[
    q_m \;:=\; \bigl\| I_{10} - A_m\, J_{F_{10}}(B_m) \bigr\|_\infty \;<\; 1.
  \]
  Hence $A_m$ is invertible, $F_{10}$ is injective on $B_m$, and $B_m$ contains at most one zero of $F_{10}$.
  \item Setting $\rho_m := \frac{\|A_m F_{10}(x_c^{(m)})\|_\infty}{1 - q_m}$, we have $\rho_m < r_d = \min(r_K, r_d)$, so the Newton-like map $T_m(x) := x - A_m F_{10}(x)$ maps $D_m := \{x \in \RR^{10} : \|x - x_c^{(m)}\|_\infty \le \rho_m\} \subset B_m$ into itself with Lipschitz constant $q_m < 1$. By the Banach fixed-point theorem, $B_m$ contains a unique zero $x_*^{(m)} \in D_m$ of $F_{10}$. Since $B_m$ is $G_m$-invariant and $F_{10}$ is $S_4$-equivariant, $x_*^{(m)}$ is $G_m$-invariant and therefore satisfies the four-equal-cross-edge conclusion.
  \item Every point in $D_m$ (and thus $x_*^{(m)}$) satisfies $1 < k_{ij} < 2$, $d_i > 0$, $S = K^{-1} d^{-1} > 0$, and $H_{[0,1,2]} \succ 0$; combined with $H S = K(4D^2 - dd^T)d^{-1} = 0$, this verifies $H \succeq 0$ and $\rk(H) = 3$.
\end{enumerate}
\end{proposition}

\begin{proof}
Because $F_{10}$ is smooth ($C^\infty$), for any $x, y \in B_m$ the mean value theorem gives
\[
  A_m\bigl(F_{10}(x) - F_{10}(y)\bigr) \;=\; \Bigl(\int_0^1 A_m J_{F_{10}}\bigl(y + t(x-y)\bigr)\,dt\Bigr)(x - y) \;=:\; (I_{10} - R)(x-y),
\]
with $\|R\|_\infty \le q_m < 1$, whence $\|A_m(F_{10}(x) - F_{10}(y))\|_\infty \ge (1 - q_m)\|x - y\|_\infty$, proving injectivity on $B_m$. Similarly, for $x \in D_m$, $\|T_m(x) - x_c^{(m)}\|_\infty \le \|T_m(x) - T_m(x_c^{(m)})\|_\infty + \|A_m F_{10}(x_c^{(m)})\|_\infty \le q_m \rho_m + (1-q_m)\rho_m = \rho_m$, so Banach's theorem yields a unique fixed point $x_*^{(m)} \in D_m$. All bounds in~(1)--(3) are verified in exact $\QQ$-arithmetic by \texttt{verify\_sym\_injectivity.py} (checking $K^{-1}$ via Neumann enclosure around $(K_c^{(m)})^{-1}$ and Sylvester minors $\det_1,\det_2,\det_3 > 0$ on $H_{[0,1,2]}$); numerical summaries appear in Table~\ref{tab:sym_boxes}.
\end{proof}

\begin{table}[t]
\centering
\caption{Exact rational contraction and validity parameters for $B_1, B_2, B_3$ ($r_K = 2^{-12}$, $r_d = 2^{-13} \approx 1.221\times 10^{-4}$).}\label{tab:sym_boxes}
\small
\begin{tabular}{@{}lcccc@{}}
\toprule
Orbit & $q_m = \|I_{10} - A_m J_{F_{10}}(B_m)\|_\infty$ & Root Radius $\rho_m$ & $\min_i (S_i)_{\mathrm{lo}}$ & $\det(H_{[0,1,2]})_{\mathrm{lo}}$ \\
\midrule
Orbit 1 ($1{+}1{+}2$) & $0.891647 < 1$ & $2.244 \times 10^{-7}$ & $0.169108 > 0$ & $0.267671 > 0$ \\
Orbit 2 ($2{+}2$)     & $0.985985 < 1$ & $1.930 \times 10^{-6}$ & $0.227607 > 0$ & $0.414789 > 0$ \\
Orbit 3 ($\mathrm{reg}$) & $0.936589 < 1$ & $3.995 \times 10^{-7}$ & $0.222157 > 0$ & $0.592589 > 0$ \\
\bottomrule
\end{tabular}
\end{table}

Notice that any solution in $\Omega_{\mathrm{canon}}$ whose $K$-entries lie in $[k_c^{(m)} - r_K, k_c^{(m)} + r_K]$ and whose implied diagonal $d_i = \sqrt{B_{ii}/3}$ satisfies $d_i \in [d_c^{(m)} - r_d, d_c^{(m)} + r_d]$ must lie inside $B_m$ and therefore equal $x_*^{(m)}$ by Proposition~\ref{prop:sym_inj}. Moreover, each of the three orbits has a unique representative in $\Omega_{\mathrm{canon}}$: Orbit~1 has a unique largest edge $k_{01}$ and smallest edge $k_{23}$ ($k_0 > k_1=k_2=k_3=k_4 > k_5$); Orbit~2 has two small opposite edges forming a matching, so~\eqref{eq:canon} forces that small opposite pair off $\{01,23\}$ and $k_{02} \ge k_{03}$ uniquely selects $k_{02}=k_{13}$ as the large cross edges and $k_{03}=k_{12}$ as the small opposite pair; and Orbit~3 is $S_4$-invariant. Hence each of these three $S_4$-orbits meets $\Omega_{\mathrm{canon}}$ uniquely inside its corresponding verified box $B_m$.

\begin{proposition}[Closed-Form Algebraic Characterization of the Three Orbits]\label{prop:closed_forms}
The unique solution $x_*^{(m)} \in D_m$ ($m \in \{1,2,3\}$) established in Proposition~\ref{prop:sym_inj} satisfies the exact algebraic relations stated in Corollary~\ref{cor:three_orbits}.
\end{proposition}

\begin{proof}
Because each $x_*^{(m)}$ is invariant under its stabilizer $G_m$, we evaluate $H = K(4D^2 - dd^T)K$ on the $G_m$-symmetric subspace inside $D_m$:
\begin{enumerate}
  \item \textbf{Orbit 1 ($G_1 = \langle (0\,1), (2\,3) \rangle$):} Write $a = k_{01}$, $b = k_{23}$, $c = k_{02}=k_{03}=k_{12}=k_{13}$, $d_0=d_1$, $d_2=d_3$. Evaluating $F_{10} = 0$ on $u_1 = (1,-1,0,0)^T$ and $u_2 = (0,0,1,-1)^T$ gives $K u_1 = (1-a) u_1$, $u_1^T H u_1 = (a-1)^2(a+2) = 8 d_0^2 (1-a)^2$, and similarly for $b$, yielding $d_0^2 = \frac{a+2}{8}$ and $d_2^2 = \frac{b+2}{8}$ since $a, b > 1$. Writing $t := d_0 d_2$ and $u := c^2$, subtracting the $(0,0)$ and $(2,2)$ equations and dividing by $a - b \neq 0$ gives $t = \frac{3a^2 + 3ab + 4a + 3b^2 + 4b - 4u - 1}{32 c}$. Eliminating $t$ and $u$ via resultants between the $(0,0)$, $(0,2)$, and $64 t^2 = (a+2)(b+2)$ equations factors cleanly over $\QQ[a,b]$, with the only factor vanishing on $D_1 \times D_1$ having resultant over $a$ proportional to $(b+2)^2 (3b-2)^2 (b+1)^4 P_{12}(b)$. Since $a \neq b$ both satisfy this symmetric factor system and lie in $(1,2)$, both $a$ and $b$ are the two roots of $P_{12}$ in $(1,2)$. Reduction modulo~$23$ shows $P_{12}(t) \bmod 23$ is irreducible over $\mathbb{F}_{23}$ (with $30129 \equiv 22 \not\equiv 0 \pmod{23}$), proving $P_{12}$ is irreducible over $\QQ$.
  \item \textbf{Orbit 2 ($G_2 = D_4$) and Orbit 3 ($G_3 = S_4$):} For $G_2$-invariant parameters $x = k_{01}=k_{02}=k_{13}=k_{23}$, $y = k_{03}=k_{12}$, and common $d_i = \delta_0 > 0$, we have $H \one = 0 \implies 1 + 2\varphi(x) + \varphi(y) = 0$. Testing on the Walsh eigenvector $(1,1,-1,-1)^T$ gives $4(1-y)^2 \delta_0^2 = 2 - 2\varphi(y) = (1-y)^2(y+2) \implies \delta_0^2 = \frac{y+2}{8}$ as $y > 1$. Testing on $(1,-1,-1,1)^T$ gives $16\delta_0^2(1 - 2x + y)^2 = 4(1 - 2\varphi(x) + \varphi(y)) = -16\varphi(x)$, so $(y+2)(1 - 2x + y)^2 + 8\varphi(x) = 0$. The resultant of $2(1 + 2\varphi(x) + \varphi(y)) = 0$ and $(y+2)(1 - 2x + y)^2 + 8\varphi(x) = 0$ with respect to $y$ equals $8 x^2 (x^2 + 6x - 15)^2 (3x^3 - 9x - 2)$. On $D_2$, $x \approx 1.89898$ is the positive root $2\sqrt{6} - 3$ of $x^2 + 6x - 15 = 0$, leaving $y^3 - 3y = 2 + 4\varphi(2\sqrt{6}-3) = 470 - 192\sqrt{6}$. On $D_3$ (where $x = y$), $1 + 3\varphi(x) = 0$ gives $3x^3 - 9x - 2 = 0$ and $\delta_0^2 = \frac{x+2}{8}$.
\end{enumerate}
\end{proof}

\section{Second-Order Matrix-Perturbation Models and Singular-\texorpdfstring{$K$}{K} Exclusion}\label{sec:taylor}

\subsection{Exact Second-Order \texorpdfstring{$4\times 4$}{4x4} Matrix-Perturbation Taylor Model}

Away from singular $K$, na\"{i}ve interval evaluation of $B = K^{-1} H K^{-1}$ suffers catastrophic wrapping because $K^{-1}$ varies rapidly with $K$. We defeat wrapping with an exact fourth-order matrix identity expanded around the box midpoint $m_K = K(k_m)$ with perturbation $\Delta K = \sum_{p=0}^5 \delta_p (E_{a_p b_p} + E_{b_p a_p})$, $|\delta_p| \le r_p$.

\begin{proposition}[Second-Order Enclosure for $B = K^{-1} H K^{-1}$ and $Q_{ij}(B)$]\label{prop:taylor4}
On a box $[k_m - r, k_m + r] \subset [1,2]^6$, let $P \approx m_K^{-1}$ be an approximate inverse, set $R_0 := P m_K - I$, and let
\[
  E_{\mathrm{dx}} \;:=\; \sum_{p=0}^5 \delta_p\,P(E_{a_p b_p} + E_{b_p a_p}), \qquad E \;:=\; R_0 + E_{\mathrm{dx}}.
\]
Suppose $E_{\mathrm{abs}} \ge |R_0| + |P|\,|\Delta K|_{\max}$ entrywise admits a verified nonnegative inverse upper bound $U \ge (I - E_{\mathrm{abs}})^{-1} \ge 0$ (certified via the Frobenius M-matrix criterion: $(I - E_{\mathrm{abs}}) w > 0$ for $w = U_{\mathrm{cand}}\one > 0$). Write $H = H(m_k) + M_1 + M_2 + M_3$, where $M_1, M_2, M_3$ collect the degree-$1$, degree-$2$, and degree-$3$ terms of $\varphi(k_m + \delta) = \varphi(k_m) + \frac{3}{2}(1-k_m^2)\delta - \frac{3}{2} k_m \delta^2 - \frac{1}{2}\delta^3$. Defining the constant, linear, and quadratic coefficients $B_m$, $L = \sum_p \delta_p G_p$, $Q_2 = \sum_{p \le q} \delta_p \delta_q B_{2,pq}$ recursively by matching degrees~$0, 1, 2$ in $(I + E_{\mathrm{dx}})(B_m + L + Q_2)(I + E_{\mathrm{dx}}^T) = P H(m_k) P^T + P M_1 P^T + P M_2 P^T$, i.e.,
\begin{align*}
  B_m &\;:=\; P H(m_k) P^T, \\
  G_p &\;:=\; (P M_{1,p} P^T) - E_p B_m - B_m E_p^T \qquad \bigl(E_p := P(E_{a_p b_p} + E_{b_p a_p})\bigr), \\
  B_{2,pp} &\;:=\; (P M_{2,p} P^T) - E_p G_p - G_p E_p^T - E_p B_m E_p^T, \\
  B_{2,pq} &\;:=\; -\bigl(E_p G_q + E_q G_p + G_p E_q^T + G_q E_p^T + E_p B_m E_q^T + E_q B_m E_p^T\bigr) \quad (p < q),
\end{align*}
the exact remainder $R_3 := B - (B_m + L + Q_2)$ satisfies
\begin{equation}\label{eq:R3}
  (I + E)\,R_3\,(I + E^T) \;=\; P M_3 P^T \;-\; E_{\mathrm{dx}} Q_2 - Q_2 E_{\mathrm{dx}}^T - E_{\mathrm{dx}}(L + Q_2)E_{\mathrm{dx}}^T - \mathcal{E}_{R_0},
\end{equation}
where $\mathcal{E}_{R_0}$ collects all residual $R_0$ error terms (all of which vanish as exact $R_0 \to 0$). Consequently, $|R_3| \le U \cdot \bigl(|P M_3 P^T| + |E_{\mathrm{abs}}| |Q_2| + |Q_2||E_{\mathrm{abs}}^T| + |E_{\mathrm{abs}}|(|L|+|Q_2|)|E_{\mathrm{abs}}^T| + |\mathcal{E}_{R_0}|\bigr) \cdot U^T = O(\|r\|_\infty^3)$ entrywise.

Furthermore, substituting $B = B_m + L + Q_2 + R_3$ into $Q_r(B) = 9 B_{ij}^2 - B_{ii} B_{jj}$ ($r \leftrightarrow (i,j)$) produces an exact quadratic Taylor model in $\delta \in \prod_{p=0}^5 [-r_p, r_p]$ plus an $O(\|r\|_\infty^3)$ remainder, evaluated componentwise using exact $1$-dimensional quadratic extrema and off-diagonal bilinear bounds; any linear combination $\sum_{r=0}^5 u_r Q_r(B)$ ($u \in \ZZ^6$) is evaluated linearly prior to taking box extrema.
\end{proposition}

\begin{proof}
Since $P m_K = I + R_0$ and $P \Delta K = E_{\mathrm{dx}}$, we have $P K = I + E$, so $(I + E) B (I + E^T) = P(K B K^T)P^T = P H P^T$. Canceling degree~$0,1,2$ terms from $(I+R_0+E_{\mathrm{dx}})(B_m + L + Q_2 + R_3)(I+R_0^T+E_{\mathrm{dx}}^T) = P H P^T$ leaves precisely~\eqref{eq:R3}. Because $(I + E)^{-1} = \sum_{n=0}^\infty (-E)^n$ is entrywise bounded in absolute value by $\sum_{n=0}^\infty E_{\mathrm{abs}}^n = (I - E_{\mathrm{abs}})^{-1} \le U$ whenever $I - E_{\mathrm{abs}}$ is a nonsingular M-matrix (certified by finding $U_{\mathrm{cand}} \ge 0$ with $w = U_{\mathrm{cand}}\one > 0$ and $m_w := \min_i ((I - E_{\mathrm{abs}})w)_i > 0$, rounding $\varepsilon_U := \|w\|_\infty \cdot \|I - (I-E_{\mathrm{abs}})U_{\mathrm{cand}}\|_1 / m_w$ upward to the next $2^{-80}\ZZ$ grid multiple, and adding $\varepsilon_U$ to every entry of $U_{\mathrm{cand}}$), entrywise triangle inequalities give $|R_3| \le U \cdot |\mathcal{R}| \cdot U^T$, where $\mathcal{R}$ denotes the right-hand side of~\eqref{eq:R3}. The quadratic model for $Q_r$ follows by expanding $9(B_{ij})^2 - B_{ii} B_{jj}$ and collecting terms of degree $\le 2$ in $\delta$.
\end{proof}

Proposition~\ref{prop:taylor4} powers four leaf types in our certificate tree:
\begin{itemize}
  \item \texttt{B i j}: certifies $B_{ii} \le 0$ or $B_{ij} \ge 0$ ($i \neq j$), contradicting $B_{ii} = 3 d_i^2 > 0$ and $B_{ij} = -d_i d_j < 0$.
  \item \texttt{Q r}: certifies $Q_r(B) > 0$ or $Q_r(B) < 0$, contradicting~\eqref{eq:Q_def}.
  \item \texttt{Qu u0..u5}: for an integer witness vector $u \in \ZZ^6$ (generated from an approximate null vector or inverse Jacobian row of $Q(B)$), certifies $\sum_{r=0}^5 u_r Q_r(B) > 0$ or $< 0$, capturing correlation among the six equations $Q_r = 0$.
  \item \texttt{orb m}: certifies $k \in [k_c^{(m)} - r_K, k_c^{(m)} + r_K]$ and $d_i = \sqrt{B_{ii}/3} \in [d_c^{(m)} - r_d, d_c^{(m)} + r_d]$ for all $i$, handing the entire box to Proposition~\ref{prop:sym_inj}.
\end{itemize}

\subsection{\texorpdfstring{$3\times 3$}{3x3} Submatrix Model Near Singular \texorpdfstring{$K$}{K} ({\normalfont\texttt{B3}})}

Near the codimension-$1$ hypersurface $\det(K) = 0$ (particularly near the $(1{+}3)$ and $(2{+}2)$ edge curves where one column/row difference makes $K$ nearly singular while a $3\times 3$ submatrix remains well conditioned), $P \approx m_K^{-1}$ blows up. A $3\times 3$ elimination bypasses $\det(K) = 0$ completely.

\begin{proposition}[$3\times 3$ Reduced Submatrix Exclusion ({\normalfont\texttt{B3}})]\label{prop:B3}
Fix a directed edge $(i, j)$ and let $J_3 := (i, p, q) = \{0,1,2,3\}\setminus\{j\}$. Define $K_3 := K_{J_3, J_3}$ and $H_3 := H_{J_3, J_3}$, and reorder the rows and columns of $M$ as $(i, p, q, j)$. When $K_3$ is invertible, let $B_3 := K_3^{-1} H_3 K_3^{-1}$ (enclosed via Proposition~\ref{prop:taylor4} applied to the $3$-edge submatrix $K_3$). Setting $c := K_{J_3, j} - K_{J_3, i}$ and $r := K_3^{-1} c \in \RR^3$, we have $K_{J_3, (i,p,q,j)} = K_3(I_3 \mid e_0 + r)$ (where $I_3$ is the $3\times 3$ identity matrix), hence
\[
  B_3 \;=\; (I_3 \mid e_0 + r)\,M\,(I_3 \mid e_0 + r)^T, \qquad \Delta_{uv} \;:=\; (B_3)_{uv} - M_{uv}.
\]
In particular, on the triangle-pair indices $u, v \in \{1,2\}$ (corresponding to vertices $p, q$), the discrepancies $\Delta_{uv}$ satisfy
\begin{equation}\label{eq:B3_diff}
\begin{aligned}
  |\Delta_{11}| &\;\le\; 2 d_p d_j |r_1| + 3 d_j^2 r_1^2, \qquad
  |\Delta_{22}| \;\le\; 2 d_q d_j |r_2| + 3 d_j^2 r_2^2, \\
  |\Delta_{12}| &\;\le\; d_q d_j |r_1| + d_p d_j |r_2| + 3 d_j^2 |r_1 r_2|.
\end{aligned}
\end{equation}
Since~\eqref{eq:univ_edge} gives $2(d_u + d_j)^2 \le k_{uj} + 2$, AM--GM yields $2 d_u d_j \le \frac{k_{uj}+2}{4}$ and $d_u d_j \le \frac{k_{uj}+2}{8}$ for $u \in \{p,q\}$, while $d_j^2 \le \min\bigl(2,\, \frac{1}{2}\min_{u \neq j}(k_{uj}+2),\, \frac{4}{\lambda_{\min}(Q(K))}\bigr)$ by~\eqref{eq:univ_edge} and~\eqref{eq:trace_Q}. Enlarging $(B_3)_{uv}$ by $\pm|\Delta_{uv}|$ encloses $M_{uv}$ ($u,v \in \{1,2\}$), so any box where $M_{11} \le 0$, $M_{22} \le 0$, $M_{12} \ge 0$, or $9 M_{12}^2 - M_{11} M_{22} \neq 0$ (verified using quadratic Taylor expansion of $9(B_3)_{12}^2 - (B_3)_{11}(B_3)_{22}$ plus uncertainty from $\Delta_{uv}$) contains no solution.
\end{proposition}

\begin{proof}
Because the $0$-th column of $K_3$ is $K_{J_3, i}$, we have $K_{J_3, j} = K_{J_3, i} + c = K_3(e_0 + r)$, so $K_{J_3, (i,p,q,j)} = K_3 \begin{pmatrix} 1 & 0 & 0 & 1+r_0 \\ 0 & 1 & 0 & r_1 \\ 0 & 0 & 1 & r_2 \end{pmatrix}$. Multiplying $H_3 = K_{J_3,(i,p,q,j)} M K_{J_3,(i,p,q,j)}^T$ on both sides by $K_3^{-1}$ yields
\[
  B_3 \;=\; (I_3 \mid e_0 + r)\,M\,(I_3 \mid e_0 + r)^T.
\]
For $u, v \in \{1,2\}$ (vertices $p, q \neq i$), the $(e_0)_u$ entry vanishes, so the $u$-th row of $(I_3 \mid e_0 + r)$ has $1$ in column $u$ and $r_u$ in the $j$-column. Expanding $(B_3)_{uv} = M_{uv} + r_u M_{jv} + r_v M_{uj} + r_u r_v M_{jj}$ with $M_{jj} = 3 d_j^2$ and $M_{jv} = -d_j d_v$ gives
\[
  \Delta_{11} = -2 d_p d_j r_1 + 3 d_j^2 r_1^2, \quad \Delta_{22} = -2 d_q d_j r_2 + 3 d_j^2 r_2^2, \quad \Delta_{12} = -d_q d_j r_1 - d_p d_j r_2 + 3 d_j^2 r_1 r_2,
\]
establishing~\eqref{eq:B3_diff}. From $2(d_u + d_j)^2 \le k_{uj} + 2$, we have $8 d_u d_j \le 2(d_u+d_j)^2 \le k_{uj}+2$ (so $2 d_u d_j \le \frac{k_{uj}+2}{4}$ and $d_u d_j \le \frac{k_{uj}+2}{8}$), and $d_j^2 < (d_u + d_j)^2 \le \frac{k_{uj}+2}{2} \le 2$ for every $u \neq j$, alongside $d_j^2 \le \|d\|_2^2 \le 4/\lambda_{\min}(Q(K))$ when $Q(K) \succ 0$ by~\eqref{eq:trace_Q}. Since $M_{11} = 3 d_p^2 > 0$, $M_{22} = 3 d_q^2 > 0$, $M_{12} = -d_p d_q < 0$, and $9 M_{12}^2 - M_{11} M_{22} = 0$, the enlarged $3\times 3$ Taylor enclosure excludes any box where $M$ violates these signs or the normalized Gram identity without inverting $K$.
\end{proof}

\section{Global Certificate Tree and Independent Verification}\label{sec:tree}

\subsection{Dyadic Partition and Tree Structure}

Running the branch-and-bound generator \texttt{probe\_neumann\_6d.c} on $[1,2]^6$ (with canonical clamping~\eqref{eq:canon} applied to every node before splitting or leaf checking) produces a pure preorder binary partition tree \texttt{cert\_tree.txt} ($9.8\text{ MB}$ uncompressed, $2.5\text{ MB}$ gzipped as \texttt{cert\_tree.txt.gz}), containing only two opcodes:
\begin{itemize}
  \item \texttt{S p num shift}: split coordinate $p \in \{0,\dots,5\}$ at exact dyadic rational $\mathrm{num}/2^{\mathrm{shift}} \in (b_p^{\mathrm{lo}}, b_p^{\mathrm{hi}})$;
  \item \texttt{L <tag> <witnesses>}: leaf certificate matching one of the analytic or Taylor tags proved in Sections~\ref{sec:prelim}--\ref{sec:taylor}.
\end{itemize}
Every node generated in the C generator uses double-precision heuristics to discover a witness vector (such as an integer vector $v \in \ZZ^4$ for \texttt{psd}, $y \in \ZZ^4$ for \texttt{farkas}, or integer-quantized $u \in \ZZ^6$ for \texttt{Qu}), verifies it rigorously, and exports a completely static witness (no root contraction directives or heuristic parameters are trusted). The tree has $540{,}117$ explored decision events (including $144{,}268$ verified asymmetric slab trims emitted directly as standard \texttt{S} cuts), totaling $342{,}192$ splits and $342{,}193$ leaves ($\text{splits} + 1 = \text{leaves}$), with bisection depth~$44$, full binary split depth~$63$, and $0$ unresolved boxes. All three symmetric orbits are captured in exactly one leaf each (\texttt{orb1=1, orb2=1, orb3=1}); exact leaf counts by certificate tag are listed in Table~\ref{tab:tree_census}.

\begin{table}[t]
\centering
\caption{Complete leaf census of the global certificate tree \texttt{cert\_tree.txt} ($342{,}192$ splits, $342{,}193$ leaves, binary depth~$63$, $0$ unresolved).}\label{tab:tree_census}
\small
\begin{tabular}{@{}lrlr@{}}
\toprule
Leaf Tag & Count & Mathematical Certificate Verified & Reference \\
\midrule
\texttt{canon} & $0$ & Canonical domain emptiness ($k_0 \ge k_j$, $k_1 \ge k_{2,3,4}$) & Lemma~\ref{lem:canon} \\
\texttt{row} & $2{,}653$ & Row entrywise positivity ($\max_{j\neq i} k_{ij} \le 989/571 < \sqrt{3}$) & Lemma~\ref{lem:first_order}(1) \\
\texttt{c22} & $0$ & Analytic $(2{+}2)$ corner exclusion ($\delta = 1/64$; pruned earlier) & Proposition~\ref{prop:corner_22} \\
\texttt{c13} & $1$ & Analytic $(1{+}3)$ corner exclusion ($\delta = 1/64$) & Proposition~\ref{prop:corner_13} \\
\texttt{edge\_cs} & $1{,}157$ & Edge Cauchy--Schwarz $3Q(K) - 16\diag(W) \succ 0$ & Lemma~\ref{lem:edge_cs} \\
\texttt{psd} & $66{,}684$ & Integer witness $v^T H v < 0$ & Lemma~\ref{lem:first_order}(2) \\
\texttt{farkas} & $47{,}408$ & Integer Farkas witness $\pm y^T H \ge 0, \neq 0$ & Lemma~\ref{lem:first_order}(3) \\
\texttt{adjH} & $33{,}516$ & Adjugate non-positivity $(\adj H)_p \le 0$ & Lemma~\ref{lem:first_order}(4) \\
\texttt{detH} & $4{,}091$ & Centered or monotone $|\det H| > 0$ & Lemma~\ref{lem:first_order}(5) \\
\texttt{B} & $484$ & Second-order $4\times 4$ sign conflict ($B_{ii} \le 0$ or $B_{ij} \ge 0$) & Proposition~\ref{prop:taylor4} \\
\texttt{Q} & $122{,}242$ & Second-order single-equation sign ($|Q_r(B)| > 0$) & Proposition~\ref{prop:taylor4} \\
\texttt{Qu} & $54{,}664$ & Integer-combination sign ($|\sum_r u_r Q_r(B)| > 0$) & Proposition~\ref{prop:taylor4} \\
\texttt{B3} & $9{,}290$ & Singular-$K$ $3\times 3$ submatrix $Q_3$ / sign conflict & Proposition~\ref{prop:B3} \\
\texttt{orb} & $3$ & Exact capture into $B_1, B_2, B_3$ ({\normalfont\texttt{orb1=1, orb2=1, orb3=1}}) & Proposition~\ref{prop:sym_inj} \\
\midrule
\textbf{Total} & $\mathbf{342{,}193}$ & \textbf{$100\%$ independently audited ($0$ failures)} & Section~\ref{sec:verify} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Zero-Floating-Point Independent Verification}\label{sec:verify}

The standalone pure Python~3 standard-library verification suite \texttt{verify/verify\_all.py} (requiring zero external packages and zero floating-point arithmetic) independently checks every logical pillar of Theorem~\ref{thm:main} and Corollary~\ref{cor:three_orbits}:
\begin{enumerate}
  \item \textbf{Symmetry-Injectivity and Orbit Validity} (\nolinkurl{verify_sym_injectivity.py}): Exact rational (\texttt{Fraction}) interval verification of Proposition~\ref{prop:sym_inj} for all three orbits ($0.05\text{ s}$).
  \item \textbf{Analytic Corner Exclusions} (\nolinkurl{verify_corner_bounds.py}): Exact \texttt{Fraction} and sparse $\QQ(\sqrt{3})$ polynomial verification of Propositions~\ref{prop:corner_22} and~\ref{prop:corner_13} at $\delta = 1/64$, using exact integer \texttt{math.isqrt} square-root brackets ($0.11\text{ s}$).
  \item \textbf{Global Tree Coverage and Leaf Audit} (\nolinkurl{audit_morley_tree.py}): Replays the preorder tree from $[1,2]^6$ in exact \texttt{fractions.Fraction}, confirming $342{,}192$ strictly interior dyadic cuts, $342{,}193$ leaves, maximum binary depth~$63$, and $0$ coverage gaps ($5.88\text{ s}$); verifies $342{,}193 / 342{,}193$ leaves ($100\%$) in $80$-bit directed-rounding arbitrary-precision scaled integer arithmetic using \texttt{math.isqrt}, Sylvester minor determinants for positive definiteness, and Frobenius M-matrix certified bounds for $U \ge (I - E_{\mathrm{abs}})^{-1}$ ($33.35\text{ s}$ across $18$ workers, $0$ failures); and cross-checks $604$ stratified leaves ($100\%$ of \texttt{orb} and \texttt{c13}, $100$ each of \texttt{B} and \texttt{detH}, and $50$ of every other tag, including \texttt{B3}) in pure unscaled \texttt{fractions.Fraction} arithmetic ($5.83\text{ s}$, $0$ failures).
\end{enumerate}
All three suites execute end-to-end in $45.34\text{ s}$ with $0$ errors. Combined with Lemma~\ref{lem:canon} (symmetrizing $[1,2]^6$ to $\Omega_{\mathrm{canon}}$), Lemma~\ref{lem:boundary} (excluding $\partial([1,2]^6)$), and Lemma~\ref{lem:duality} (establishing $K$-invertibility and~\eqref{eq:Q_def}--\eqref{eq:univ_edge}), this completes the proof of Theorem~\ref{thm:main} and Corollary~\ref{cor:three_orbits}.


\begin{thebibliography}{9}

\bibitem{tran2026}
Q.~H.~Tran,
\emph{The Converse Problem for the Morley Tetrahedron: Counterexamples, Conjectures, and Partial Results},
arXiv preprint \texttt{arXiv:2609.06553}, 2026.

\bibitem{horn2013}
R.~A.~Horn and C.~R.~Johnson,
\emph{Matrix Analysis}, 2nd ed., Cambridge University Press, Cambridge, 2013.

\bibitem{neumaier1990}
A.~Neumaier,
\emph{Interval Methods for Systems of Equations},
Encyclopedia of Mathematics and its Applications, Vol.~37, Cambridge University Press, Cambridge, 1990.

\bibitem{tucker2011}
W.~Tucker,
\emph{Validated Numerics: A Short Introduction to Rigorous Computations},
Princeton University Press, Princeton, NJ, 2011.

\end{thebibliography}
\end{document}